\documentclass[11pt,a4paper]{article}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{22,63,101}
\usepackage[colorlinks=true,allcolors=inkblue]{hyperref}
\hypersetup{pdftitle={Last-iterate convergence and communication through play in zero-sum games},
 pdfsubject={Bandit feedback with hidden opponent actions},pdfauthor={Dimitris Moustakas}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\gap}{\operatorname{Gap}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\MI}{\mathsf I}
\newcommand{\Ent}{\mathsf H}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\eps}{\varepsilon}
\newcommand{\A}{\mathcal A}
\newcommand{\U}{\mathcal U}
\newcommand{\C}{\mathcal C}
\newcommand{\F}{\mathcal F}
\numberwithin{equation}{section}
\begin{document}
\begin{center}
  {\LARGE\bfseries Last-iterate convergence and communication\\[.12em]
   through play in zero-sum games\par}
  \vspace{.7em}
  {\large Dimitris Moustakas\par}
  \vspace{.35em}
  {\small 15 December 2026\par}
\end{center}

\begin{abstract}
Two players repeatedly play an unknown zero-sum matrix game. Each
observes her own action and a noisy payoff. We give local learning
rules under which the duality gap of the strategies played at date
$t$ is $\widetilde O(t^{-1/2})$ for every fixed matrix size. The
bound holds in root mean square and with high probability at all
dates, including those on which the players communicate through
their choices of mixed strategies. The players compute a Newton
step for a game with logarithmic barriers. When one player can
have little effect on the other's observations, the terms the
other player needs from her are small.

On a family of two-by-two games the column player knows her optimal
strategy. How far must she depart from it for the row player to
learn hers to root-mean-square error $O(T^{-1/2})$? The least
cumulative expected squared departure is of order $T$ if she uses
past payments alone and of order $\log T$ if she also uses her
own past actions. The corresponding minimax orders for the sum of
expected squared duality gaps are $\sqrt T$ and $\log T$.
\end{abstract}

\section{Introduction and results}\label{sec:main}

Suppose that the column player already knows her optimal strategy.
Should she play it? In the following games of Fiegel et al.~\cite{harder}
the answer depends on what the row player still has to learn. Let
\begin{equation}\label{eq:game}
 M_\theta=
 \begin{pmatrix}2/3-\theta&1/3+\theta\\1/3&2/3\end{pmatrix},
 \qquad |\theta|\le 1/12 .
\end{equation}
The row player pays the column player either zero or one, with mean
given by the chosen entry. The column player can guarantee $1/2$ by
tossing a fair coin. If she does this at every date, the row player
sees a fair coin toss whichever row she chooses. Yet the optimal
probability of the first row is $1/(2-6\theta)$.

Now suppose the row player uses the first row with probability $p$.
The difference between the two column payoffs is
$(2/3-2\theta)p-1/3$. The column player can estimate this difference
from her own actions and payoffs. If she varies the bias of her coin
in proportion to her estimate, the row player can detect the change
in her own payoffs. In Section~\ref{sec:two} we use the difference
between two batch averages to contract the distance to equilibrium.
Neither player needs to estimate $\theta$.

This is implicit communication. The column player uses information
private to her in choosing a distribution, and the row player uses the
effect of this choice on the law of her observations. The difficulty
in a general game is twofold. A change large enough to be detected
may make the distribution exploitable. Also, two distributions of
one player may give the other exactly the same observations. We
show that the players can learn at the optimal time exponent even
when both difficulties arise in the same game.

\subsection{The game}

Let $M\in[0,1]^{m\times n}$, $d=m+n$. The row player minimizes and
the column player maximizes $x\tr M y$ on $\Delta_m\times\Delta_n$,
where $\Delta_k$ denotes the probability simplex in $\R^k$. For
$z=(x,y)$ write
\[
  \gap_M(z)=\max_j(M\tr x)_j-\min_i(My)_i .
\]
This is the sum of the two gains from unilateral deviation. We omit
the subscript when the game is clear.

At date $t$ the players independently sample $I_t$ and $J_t$ from
$x_t$ and $y_t$, conditional on the joint past. They observe their
respective actions and losses $L^x_t,L^y_t$ of absolute value at most
one. Given the joint past and $(I_t,J_t)=(i,j)$, the conditional means
of the losses are $M_{ij}$ and $-M_{ij}$. We allow a common payment
$L^x_t=-L^y_t$, as in \eqref{eq:game}, and also separate observations.
We impose no other independence assumption on the losses.

A pair of \emph{local rules} consists of maps, the same for all $M$,
of the form
\begin{equation}\label{eq:local}
 x_t=f^x_t\big((I_s,L^x_s)_{s<t}\big),\qquad
 y_t=f^y_t\big((J_s,L^y_s)_{s<t}\big).
\end{equation}
The players know the action counts, their roles and the date. The
maps can be chosen jointly in advance. During play the only observations
are those in \eqref{eq:local}. In particular the players have no
external channel for sending messages and no shared randomization.
We evaluate the gap at the pair $(x_t,y_t)$ used for sampling, before
averaging over any of the past observations.

\begin{theorem}\label{thm:main}
For every $m,n$ and $0<\delta<1$ there is a pair of local rules
independent of the horizon with the following property. For every
$M$ and every loss law as above, with probability at least $1-\delta$,
simultaneously for all $t\ge1$,
\begin{equation}\label{eq:bound}
 \gap_M(x_t,y_t)\le
 C d^{5/2}\sqrt{\log(ed)}
 \sqrt{\frac{\log(et)\log(edt/\delta)}{t}} .
\end{equation}
The same rules satisfy the same bound on
$(\E\gap_M(x_t,y_t)^2)^{1/2}$ at every $t$. All distributions played
have full support. The constant $C$ is absolute.
\end{theorem}

For each $t$, even on \eqref{eq:game}, every pair of rules has
root-mean-square gap at least $c/\sqrt t$ for some $\theta$.
We prove this in Section~\ref{sec:two}. Duplicating rows and columns
gives the same lower bound for all $m,n\ge2$. The upper bound
targets the time exponent. Its constants and dimension factor are
large.

\subsection{Feedback and communication}

Cai, Luo, Wei and Zheng~\cite{cai,average} study last-iterate
convergence with bandit feedback. In the matrix game of \cite{cai}
the players observe their own actions and a common payment.
Fiegel et al.~\cite{log} obtain a high-probability bound of order
$\widetilde O(t^{-1/4})$ using a logarithmic barrier. When the players
also observe each other's actions, Hait et al.~\cite{hait} obtain
$\widetilde O(t^{-1/2})$ and Zhang~\cite{zhang} obtains
$\widetilde O(\sqrt{m/t})$ when $m=n$.

The distinction between the two actions in \eqref{eq:local} matters
for the lower bound of Fiegel et al.~\cite{harder}. In Section~4 they
discuss the difficulty of ruling out communication through play.
Theorem~5.1 and Remark~5.2 impose an additional restriction on the
games \eqref{eq:game}. In the notation of Appendix~A of that paper,
\emph{both} distributions at date $t$ are functions of
\begin{equation}\label{eq:reduced}
 H_t=(\omega,I_1,L_1,\ldots,I_{t-1},L_{t-1}),
\end{equation}
where $L_s$ is the common payment and $\omega$ denotes randomization
apart from the draws of the actions. In particular the column
player cannot use her past sampled columns to change her distribution
while $H_t$ is held fixed. This matters even though her optimal
distribution is known. Theorem~\ref{thm:main} permits precisely such
changes. It leaves the lower bound under \eqref{eq:reduced} intact.
For local rules on this family, Corollary~\ref{cor:memory} shows that
\eqref{eq:reduced} means precisely that the column player chooses
her distribution from the past payments alone.

How far must the column player bias her coin? Corollaries
\ref{cor:memory} and~\ref{cor:cumulative} give the sharp orders below
on \eqref{eq:game}. The row player uses her actions and payments
in both cases. There is no shared seed. Each sum is taken in
expectation and maximized over a single choice of game.
\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\hline
 & \multicolumn{2}{c}{Column player uses}\\
 & Payments alone & Payments and own actions\\
\hline
Anytime root-mean-square gap at $t$
  & $t^{-1/4}$ & $t^{-1/2}$\\
Sum of squared biases for row error $O(T^{-1/2})$
  & $T$ & $\log T$\\
Sum of squared gaps through $T$
  & $\sqrt T$ & $\log T$\\
\hline
\end{tabular*}
\end{center}
The second row imposes an accuracy requirement only on the row
player's probability of playing her first action. A fixed bias
suffices but keeps the gap bounded away from zero. When each
player remembers her own actions, the two-batch rule attains all
three bounds simultaneously. Theorem~\ref{thm:info} relates these
costs to the information that the current payment reveals about
the column mixture given the row player's history and current row.

Boursier and Perchet~\cite{bp} use collisions between players in
multiplayer bandits to communicate statistics. Shi et al.~\cite{shi}
show how to do this when collisions are unobserved. Here the players
have opposite interests in the stage game. We design both learning
rules for self-play. Our result gives no incentive guarantee for
following either rule in the repeated game. A further difference
concerns the cost of communication. Each distribution used to convey
information is subject to the same last-iterate bound as any other
distribution.

\subsection{The argument}

Fix a barrier parameter $\mu$. If a row has probability $x_i$, the
quantity we need to estimate is its expected loss multiplied by $x_i$.
The row player gets an unbiased observation of this product by
recording her loss when she samples row $i$ and zero otherwise. This
is useful when an optimal strategy assigns little or no mass to a row.

In suitable coordinates the Newton equation for the regularized game
has matrix
\[
 H=\begin{pmatrix}I&B\\-B\tr&I\end{pmatrix}.
\]
The two blocks of the normal equations separate. To compute her block
the row player needs to know how a change of her distribution affects
the column losses. She can measure the effect in the opposite
direction. We use this second effect to convey the first.

The norm of $B$ can be as large as $1/\mu$. We first solve the
scaling problem with $B$ replaced by $sB$ for small $s$. Each
player then uses her part of the solution to choose the size and
directions of her next changes. We double $s$ until it reaches one.
At each scale the sender finds a direction in which a displacement
of her strategy is detectable, or the terms she needs to convey
are negligible. She uses the two signs of the displacement to send
binary digits. Appendix~\ref{sec:directions} gives an alternative
in which the size of the displacement conveys a projection of a
loss vector.

The players decrease $\mu$ after each Newton step. One inaccurate
step early in play could invalidate all later estimates. This would
be especially troublesome for the mean-square assertion.
In Section~\ref{sec:recovery} we allow each player to restart on
her own. The proof uses the fact that if one player fails to detect
the other's restart, her own first-order conditions remain
approximately satisfied throughout it.

\section{A player who knows her optimal strategy}\label{sec:two}

In \eqref{eq:game} let $p,q$ be the probabilities of the first row
and the first column. In this section and the next we write
$z=(p,q)$. Put $a=2/3-2\theta$. The value is $1/2$ and the unique
equilibrium is $z_*=(p_*,1/2)$, where $p_*=1/(3a)$. Writing
$u_+=\max(u,0)$, we have
\begin{equation}\label{eq:gap2}
 \gap_\theta(p,q)=
 \tfrac a2|p-p_*|+\tfrac13(q-1/2)_+
                 +(1/3-2\theta)(1/2-q)_+ .
\end{equation}
In particular the gap is comparable to the distance from $z_*$,
with absolute constants. For a given pair of rules let
\[
 R_t=\sup_{|\theta|\le1/12}
       \big(\E_\theta\gap_\theta(z_t)^2\big)^{1/2}.
\]

\begin{proposition}\label{prop:two}
There is a pair of local rules for which $R_t\le C/\sqrt t$ at
every date. For any pair of rules, even if both players observe
the full past, $R_t\ge c/\sqrt t$.
\end{proposition}

\begin{proof}
For each player take the expected loss of the first action minus
that of the second, against the other player's distribution. The
two differences form the vector
\[
 F(z)=aJ(z-z_*),\qquad
 J=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
A player using probability $u$ for her first action, sampling $A$
and observing loss $L$, estimates her difference by
\[
    L\left(\frac{\one_{\{A=1\}}}{u}
          -\frac{\one_{\{A=2\}}}{1-u}\right).
\]
Start at $(1/2,1/2)$. In period $k=0,1,\ldots$ play the current
pair $z$ for $N=2^k$ dates, obtaining the two sample averages
$\widehat F$. Play $z'=z-\widehat F/32$ for the next $N$ dates and
form $\widehat F'$ in the same way. Take as the next pair
\[
             z^+=\Pi_{[1/4,3/4]^2}
                     \big(z-64(\widehat F'-\widehat F)\big).
\]
Here and below $\Pi$ denotes Euclidean projection. Each player
performs just her coordinate of the calculation. The first estimates
are bounded by four in absolute value, so both coordinates of $z'$
belong to $[1/8,7/8]$.

Write $\xi=\widehat F-F(z)$ and $\xi'=\widehat F'-F(z')$.
Since $J^2=-I$, the error before projection is
\begin{equation}\label{eq:contraction}
 (1-2a^2)(z-z_*)+2aJ\xi+64(\xi-\xi').
\end{equation}
Both estimation errors have root mean square at most $C/\sqrt N$
by conditional centering within each batch. The projection fixes
$z_*$ and $|1-2a^2|\le1/2$ for $1/2\le a\le5/6$. Thus the
root-mean-square distance $r_k$ at the start of period $k$ satisfies
$r_{k+1}\le r_k/2+C2^{-k/2}$. Summing gives $r_k=O(2^{-k/2})$.
The formula for $z'$ gives the same bound for the second batch.
Now use \eqref{eq:gap2} and $t<2^{k+2}$ in period $k$.

For the converse, compare $\theta=0$ and $\theta=h$ with
$h=c_0/\sqrt t$ and $0<c_0\le1/12$. Given the same full history,
including any initial randomization, the action kernels agree.
The conditional Bernoulli means lie in $[1/4,3/4]$ and differ by
at most $h$. The chain rule for relative entropy therefore bounds
the divergence of the history laws before $t$ by $Cth^2$. Take
$c_0$ small enough that this is at most $1/2$. By Pinsker's
inequality the total variation distance is at most $1/2$.
Classify the two games by the optimal row probability nearer to
$p_t$. In one of the games the error probability is at least $1/4$.
The optimal probabilities differ by at least $3h/2$, so an error
costs at least $3h/16$ in gap by \eqref{eq:gap2}.
\end{proof}

Consider just the column player's part of the second batch.
The change in the row loss difference is $a(q'-q)$, where
$q'-q=-\widehat F_2/32$. Even though the row player never sees
a sampled column, her next observations carry information about a
statistic of the column player's samples. The factor $a$ need not
be known for \eqref{eq:contraction} to hold.

\section{How far must the column player move?}\label{sec:information}

On the Bernoulli family \eqref{eq:game}, write $p_*(\theta)=1/(2-6\theta)$.
We measure the column player's cumulative squared departure from
her optimum and the row player's error by
\begin{equation}\label{eq:cost}
 B_T=\sup_\theta\sum_{s<T}\E_\theta(q_s-1/2)^2,\qquad
 e_T=\sup_\theta\big(\E_\theta(p_T-p_*(\theta))^2\big)^{1/2}.
\end{equation}
The sum stops before date $T$ since the players choose $p_T$ and
$q_T$ before observing that date's payment. A single value of
$\theta$ applies to the whole sum.

\subsection{Information in the payments}

For the lower bounds we allow the column player to see the full
history $(H_t,J_1,\ldots,J_{t-1})$. The row player sees $H_t$ as
in \eqref{eq:reduced}. The seed $\omega$ is independent of the
game and all fresh draws. Thus $p_t$ is a function of $H_t$ and
$q_t$ a function of the full history. This includes the local
rules \eqref{eq:local} for common payments.

For a finitely supported prior $\pi$ on $[-1/12,1/12]$, first draw
$\Theta$ from $\pi$ and then play $M_\Theta$. Write $\MI_\pi$ for
mutual information in nats under this law. Define
\begin{equation}\label{eq:info}
 \C_T=\sup_{\pi}\sum_{s<T}
            \MI_\pi(q_s;L_s\mid H_s,I_s).
\end{equation}
The input here is the probability $q_s$. The summand vanishes
whenever $q_s$ is known from $H_s$, even if the payment reveals
the realized column $J_s$.
The prior in \eqref{eq:info} is used only in evaluating the rules.
It may depend on $T$.

To interpret this quantity, put
\[
 b_1(\theta)=1/3-2\theta,\qquad b_2(\theta)=-1/3 .
\]
Conditional on the full past, the game and $I_s=i$, the probability
of a payment of one is
\begin{equation}\label{eq:channel}
                  1/2+b_i(\Theta)(q_s-1/2).
\end{equation}
For a fixed game, conditional on $H_s,I_s$, all dependence of
$L_s$ on the past columns goes through $q_s$. Since both slopes
are nonzero, the payment is conditionally independent of the past
columns exactly when $q_s$ is determined by $H_s$. Indeed, given
$H_s$, the fresh row draw is independent of the past columns.
Moreover all the games have equivalent laws on finite histories,
since the action kernels coincide at a given history and both
payments have positive probability. Thus a version of $q_s$ that is
a function of $H_s$ in one game works in all of them. Taking point
masses among the priors shows that $\C_T=0$ exactly under the
reduced-history restriction through date $T-1$.

For a nondegenerate prior the summand measures statistical dependence
under uncertainty about the game. It can include information common
to the payment and the mixture through $\Theta$. Even in a fixed
game an ordinary reinforcement rule can give a positive summand.
For example, start at $q_1=1/2$ and increase the probability of the
sampled column by $1/4$ if $L_1=1$. On that event both columns
remain possible given $H_2$, and the two possible mixtures give
different payment laws at date two. Thus a positive value in
\eqref{eq:info} need not signify deliberate coding. In our construction
the decoding operation itself identifies the communication.

\begin{theorem}\label{thm:info}
For every $T$ we have $\C_T\le B_T$. For every $0<w\le1/12$,
\begin{equation}\label{eq:trade}
 \log\frac{c w}{e_T}
 \ \le\ \min\big\{B_T,\ \C_T+18w^2B_T\big\}
\end{equation}
for an absolute $c>0$. The bound holds also if $p_T$ in
\eqref{eq:cost} is replaced by any estimate of $p_*(\theta)$
based on $H_T$, with the same estimation rule in every game.
\end{theorem}

\begin{proof}
Write $P_u$ for the Bernoulli law of parameter $u$ and
$\delta_s=q_s-1/2$. Fix a prior $\pi$ supported on $[-w,w]$.
The seed is independent of $\Theta$ and the row draw given $H_s$
carries no information about it. Thus
\begin{equation}\label{eq:chain}
 \MI_\pi(\Theta;H_T)=
       \sum_{s<T}\MI_\pi(\Theta;L_s\mid H_s,I_s).
\end{equation}
We bound the right side in two ways. We use
$\KL(P_u\Vert P_v)\le (u-v)^2/(v(1-v))$. The expected divergence
of a conditional law from any reference law depending only on the
conditioning variables bounds the corresponding conditional mutual
information from above. This follows by adding and subtracting the
log density of the conditional marginal.

First add $q_s$ to the first argument of each summand in
\eqref{eq:chain}. By \eqref{eq:channel}, comparison with a fair coin
gives
\[
 \MI_\pi((\Theta,q_s);L_s\mid H_s,I_s)
 \le \E_\pi\!\left[4b_{I_s}(\Theta)^2\delta_s^2\right]
 \le \E_\pi\delta_s^2 .
\]
The sum of these expectations is at most $B_T$ since it averages
the cumulative departure over $\pi$. Thus $\MI_\pi(\Theta;H_T)\le B_T$.
Dropping $\Theta$ from the first argument gives the same bound on
the sum in \eqref{eq:info}. Taking $w=1/12$ allows every prior
in that supremum, so $\C_T\le B_T$.

Next apply the chain rule with $q_s$ first. This gives
\[
 \MI_\pi(\Theta;H_T)
 \le \C_T+\sum_{s<T}\MI_\pi(\Theta;L_s\mid H_s,I_s,q_s).
\]
In the last term take as reference the payment law at $\theta=0$
with the same $q_s$ and $I_s$. Its parameter $v$ belongs to
$[1/3,2/3]$, and the true parameter differs from $v$ by at most
$2w|\delta_s|$. Since $v(1-v)\ge2/9$, the sum is at most
$18w^2 B_T$.

For a bound in the other direction, let $\widehat p$ be any estimate
based on $H_T$ with worst-case root-mean-square error $e_T$.
This error is positive since the
finite history laws are equivalent and $p_*$ is nonconstant.
Take $\pi$ uniform on the grid $-w+j e_T$, $0\le j\le
\lfloor 2w/e_T\rfloor$. Write $D$ for the index drawn and
$\widehat D$ for the index whose optimal row probability is nearest
to $\widehat p$. As $p_*'$ is bounded below by a positive constant,
\[
 \E_\pi|D-\widehat D|
 \le \frac{C}{e_T}\E_\pi|\widehat p-p_*(\Theta)|\le C .
\]
Comparison with the mass function $2^{-|j|}/3$ on the integers
bounds $\Ent(D-\widehat D)$ by
$\log 3+(\log 2)\E_\pi|D-\widehat D|$. Since $\widehat D$ is
determined by $H_T$,
\[
 \MI_\pi(\Theta;H_T)=\Ent(D)-\Ent(D\mid H_T)
   \ge\log(2w/e_T)-\Ent(D-\widehat D)
   \ge\log(cw/e_T).
\]
Combining the bounds proves \eqref{eq:trade}.
\end{proof}

Taking $w=1/12$ in the first bound of \eqref{eq:trade} and
$w=1/(12\sqrt{1+B_T})$ in the second gives, for a smaller absolute
constant $c>0$,
\begin{equation}\label{eq:two-costs}
 \log\frac{c}{e_T}\le B_T,\qquad
 \log\frac{c}{e_T\sqrt{1+B_T}}\le\C_T\le B_T .
\end{equation}
In particular, under \eqref{eq:reduced},
\begin{equation}\label{eq:reduced-cost}
                    e_T^2(1+B_T)\ge c^2 .
\end{equation}
Put $S_T=1+\sum_{s<T}R_s^2$. By \eqref{eq:gap2}, $e_T\le4R_T$ and
$B_T\le36(S_T-1)$, so $\log(c/(24R_T\sqrt{S_T}))\le\C_T\le36(S_T-1)$.
Thus if $R_t=O(t^{-1/2}\log^a(et))$ for some fixed $a\ge0$, then
\[
 \C_T\ge \tfrac12\log T-(2a+1/2)\log\log(eT)-O(1).
\]
For the two-batch rule of Proposition~\ref{prop:two}, both
$\C_T$ and $B_T$ are of order $\log T$.

\subsection{The value of remembering one's actions}

\begin{corollary}\label{cor:memory}
Consider the local rules \eqref{eq:local} on the Bernoulli games
\eqref{eq:game}, without a seed. The reduced-history condition
\eqref{eq:reduced} holds if and only if, at every date $t$, the
column probability $q_t$ is almost surely a function of
$L_1,\ldots,L_{t-1}$ alone.

For row error $e_T=O(T^{-1/2})$, the least possible order of $B_T$
is $T$ under this restriction and $\log T$ when the column player
may use her own actions. The optimal uniform anytime rates for
$R_t$ are respectively $t^{-1/4}$ and $t^{-1/2}$. The row player
uses her actions and payments in both cases.
\end{corollary}

\begin{proof}
Fix a payment history $\ell$ of length $t-1$. Let $\mathcal I(\ell)$
and $\mathcal J(\ell)$ be the sets of row and column histories
possible given $\ell$. Every pair $(i,j)$ in
$\mathcal I(\ell)\times\mathcal J(\ell)$ is possible given $\ell$.
Indeed, pairing $i$ with $j$ leaves each player's local history
unchanged at every date. Each prescribed action thus has positive
probability. Given the joint past, the two actions are drawn
independently, and either payment is possible at every entry.

By locality $q_t=u(j,\ell)$, whereas \eqref{eq:reduced} gives
$q_t=v(i,\ell)$. Fixing one $i\in\mathcal I(\ell)$ shows that
$u(j,\ell)$ is constant in $j$. Conversely, if $q_t$ depends only
on $\ell$, then $H_t$ determines both $p_t$ and $q_t$.

If $e_T\le K/\sqrt T$, then \eqref{eq:two-costs} requires
$B_T\ge\tfrac12\log T+\log(c/K)$, and under \eqref{eq:reduced}
we have $B_T\ge c^2T/K^2-1$ by \eqref{eq:reduced-cost}.
With both players using their own actions, Proposition~\ref{prop:two}
attains the logarithmic order and gives the sharp rate for $R_t$.

For the two upper bounds under \eqref{eq:reduced}, let the column
player use $q_s=1/2+h_s$ for a deterministic sequence
$0<h_s\le1/4$. The row player starts at $p_1=1/2$ and for $t>1$
takes
\[
 \widehat\theta_t=\Pi_{[-1/12,1/12]}
 \left(\frac{\sum_{s<t}h_s\one_{\{I_s=1\}}
           (1/2+h_s/3-L_s)/p_s}{2\sum_{s<t}h_s^2}\right),
 \qquad p_t=p_*(\widehat\theta_t).
\]
The conditional mean of summand $s$ in the numerator is
$2\theta h_s^2$ and its conditional variance is at most $C h_s^2$
since $p_s\ge2/5$. The centered summands are martingale differences.
Projection and the bounded derivative of $p_*$ therefore give
$e_t\le C/\sqrt{\sum_{s<t}h_s^2}$.

Taking $h_s=1/4$ gives $B_T=(T-1)/16$ and $e_T=O(T^{-1/2})$.
The column player then stays a fixed distance from equilibrium.
Taking $h_s=s^{-1/4}/4$ gives $\sum_{s<t}h_s^2$ of order $\sqrt t$
and hence $R_t=O(t^{-1/4})$ by \eqref{eq:gap2}. A uniform anytime
bound $R_t=o(t^{-1/4})$ would imply both $e_T^2=o(T^{-1/2})$ and
$B_T=o(\sqrt T)$, contradicting \eqref{eq:reduced-cost}.
\end{proof}

\paragraph{Other matrix sizes.}
With a shared seed and a common payment, the players can attain a
root-mean-square gap of order $O_{m,n}(t^{-1/4})$ for every fixed
matrix size even if they discard both sampled actions.
Use the synchronized exploration schedule of
\cite[Section~6]{harder}. For a shared uniform $U$ on $[0,1)$ explore
when $\lfloor\sqrt t+U\rfloor$ increases. Cycle through all pairs of
rows of the two matrices
$A_k=(I_k+\one\one\tr/k)/2$, $k=m,n$, interpreted as mixed strategies.
The mean payments are the entries of $A_m M A_n\tr$. Both matrices
are invertible. At other dates play an equilibrium, chosen by a
fixed common rule, of the matrix recovered from the empirical means.
Use uniform play until the first cycle is complete. Conditional on $U$,
each entry has order $\sqrt t$ observations for large $t$, and the
expected squared maximum entrywise error is $O_{m,n}(t^{-1/2})$.
The gap at an equilibrium of an estimated matrix is at most twice
this maximum absolute error. The probability of exploring at date
$t$ is $\sqrt t-\sqrt{t-1}$. These two bounds give the asserted rate.

\subsection{Cumulative squared gap}

The worst game at one date need not be the worst at another.
We now require a single game to account for the entire sum. Put
\begin{equation}\label{eq:cumulative}
 D_T=\sup_\theta\sum_{t=1}^T\E_\theta\gap_\theta(z_t)^2 .
\end{equation}

\begin{corollary}\label{cor:cumulative}
On \eqref{eq:game} the infimum of $D_T$ over local rules is of
order $\log T$. If the column player uses only past payments,
the infimum is of order $\sqrt T$. Both upper bounds are attained
by rules independent of $T$.
\end{corollary}

\begin{proof}
The average $\bar p_T=T^{-1}\sum_{t=1}^T p_t$ is determined by
$H_T$. For each fixed $\theta$, Jensen's inequality and
\eqref{eq:gap2} give
\[
 \E_\theta(\bar p_T-p_*(\theta))^2
 \le \frac{16}{T}\sum_{t=1}^T \E_\theta\gap_\theta(z_t)^2 .
\]
Thus $\bar p_T$ has worst-case root-mean-square error at most
$4\sqrt{D_T/T}$, and $B_T\le36D_T$. Apply \eqref{eq:two-costs}
to this estimate to obtain
\[
 36D_T\ge\log\frac{c\sqrt T}{4\sqrt{D_T}} .
\]
Since $\log D_T\le D_T$, this implies $D_T=\Omega(\log T)$.
Under \eqref{eq:reduced}, \eqref{eq:reduced-cost} further gives
$16D_T(1+36D_T)\ge c^2T$, giving $D_T=\Omega(\sqrt T)$. For the
reverse bounds sum the squared anytime guarantees of
Corollary~\ref{cor:memory}.
\end{proof}

\section{The regularized game}\label{sec:geometry}

We return to an arbitrary matrix $M$ and begin the proof of
Theorem~\ref{thm:main}. Norms are Euclidean for vectors and
operator norms for matrices, except that $\|\cdot\|_{\rm F}$ denotes
the Frobenius norm. We write the proof for $m,n\ge2$. The end of
Section~\ref{sec:solve} covers games with a single row or column.

Fix $\mu>0$. Add $-\mu\sum_i\log x_i$ to the row player's loss
and $-\mu\sum_j\log y_j$ to the column player's loss. At an interior
pair $z=(x,y)$ write $X=\diag(x)$, $Y=\diag(y)$ and
\[
  \A=\begin{pmatrix}0&M\\-M\tr&0\end{pmatrix},
  \qquad D=\diag(X,Y).
\]
Here $\diag$ applied to matrices forms a block diagonal matrix.
Let the columns of $Q_x$ be an orthonormal basis of $x^\perp$
and put $R_x=XQ_x$. Define $Q_y,R_y$ in the same way, and let
$Q=\diag(Q_x,Q_y)$ and $R=DQ$. Each player chooses her basis as a
fixed function of her own distribution and retains it throughout
the calculations at $z$. The columns of $R_x$ span the vectors
whose entries sum to zero. A change from $z$ to $z+Rh$ with
$\norm h<1$ preserves both probability sums and strict positivity.

The first-order conditions for the two players are $g=0$, where
\begin{equation}\label{eq:g}
       g=g_\mu(z)=Q\tr(D\A z/\mu-\one).
\end{equation}
Indeed, for the row player these conditions say that
$My-\mu X^{-1}\one$ is constant across rows. The derivative of the
two loss gradients together is $\A+\mu D^{-2}$. Restricting to
the two tangent spaces at $z$ gives the Newton equation
\begin{equation}\label{eq:Newton}
 (I+K)h=-g,\qquad K=\frac{R\tr\A R}{\mu}
 =\begin{pmatrix}0&B\\-B\tr&0\end{pmatrix},
 \qquad B=\frac{R_x\tr M R_y}{\mu}.
\end{equation}
In fact $R\tr D^{-2}R=I$. We have
$\norm B\le\|XMY\|_{\rm F}/\mu\le1/\mu$.

With two actions each, let $x=(p,1-p)$ and take
$Q_x=(1-p,-p)\tr/\sqrt{p^2+(1-p)^2}$. Put
$\lambda(p)=p(1-p)/\sqrt{p^2+(1-p)^2}$. Using the same convention
for the column player gives
\[
 B=\frac{\lambda(p)\lambda(q)}{\mu}
        (M_{11}-M_{12}-M_{21}+M_{22}),\qquad
 (I+K)^{-1}=\frac{I-BJ}{1+B^2}.
\]
Thus the identity used in \eqref{eq:contraction} applies also near
the boundary. The factors $\lambda(p)$ and $\lambda(q)$ allow
different sizes of changes for the two players.

\begin{lemma}\label{lem:central}
If $\norm g\le1$, then $\gap(z)\le2d\mu$. For every $\norm h<1$,
\begin{equation}\label{eq:new}
 \norm{g_\mu(z+Rh)}
 \le(1+\norm h)\norm{g+(I+K)h}+\norm h^2 .
\end{equation}
Suppose $\norm g\le1/16$.
\begin{enumerate}
\item[(i)] If $\norm{g+(I+K)h}\le1/256$, then
$\norm h<1/4$ and $\norm{g_\mu(z+Rh)}\le1/64$.
\item[(ii)] If $\norm h,\norm{Kh}\le1/4$, then
$\gap(z+Rh)\le2d\mu$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $XMy/\mu=\one+Q_xg_x+c_x x$. If $\norm g\le1$ then
$\one+Q_xg_x\ge0$. Every row loss is at least $\mu c_x$ and
the mixed loss is at most $\mu(c_x+m+\sqrt m)$. Bound the column
player's gain in the same way and add.

Let $w=Qh$ and let $Q'$ denote the bases at $z+Rh$. The new diagonal
matrix is $(I+\diag(w))D$. The vector
$D\A z/\mu-\one+D\A Rh/\mu$ is the sum of $Q(g+Kh)$ and multiples
of $x$ and $y$ in their respective blocks. Multiplication by
$I+\diag(w)$ takes these multiples to multiples of the new
distributions. Hence
\[
 g_\mu(z+Rh)=(Q')\tr\big[Q(g+(I+K)h)+\diag(w)Q(g+Kh)\big].
\]
This gives \eqref{eq:new}. Skew symmetry gives
\begin{equation}\label{eq:skew}
          \norm{(I+sK)v}^2=\norm v^2+s^2\norm{Kv}^2
                      \qquad (s\in\R).
\end{equation}
In (i) we obtain $\norm h\le17/256$ before applying
\eqref{eq:new}. In (ii) use $\norm{g+(I+K)h}\le1/16+1/4+1/4$
in \eqref{eq:new} to get a residual smaller than one.
\end{proof}

\subsection{Observations at a fixed pair}

Call $z$ the base pair. A batch consists of consecutive dates on
which both players hold their distributions fixed. Whenever a player
uses a batch for estimation she plays her base distribution.
For instance, if the column player plays $y+R_y h_y$ for $N$
dates, the row player plays $x$ and computes
\begin{equation}\label{eq:batch}
 Q_x\tr\left(\frac1{N\mu}\sum_{a=1}^N L_a^x e_{I_a}-\one\right).
\end{equation}
We number the dates within the batch from one. The conditional mean
of $L_a^x e_{I_a}$ given the full past at that date is
$XM(y+R_yh_y)$. Thus the row player estimates $g_x+Bh_y$.
With the roles reversed the column player estimates
$g_y-B\tr h_x$. At the base pair both estimate their own blocks of
$g$. In particular no estimate requires dividing by the probability
of a rarely sampled action. Section~\ref{sec:time} gives a common
batch length for any required error.

\section{Computing a step through play}\label{sec:solve}

The players will make temporary changes of distribution to estimate
the terms in \eqref{eq:Newton}. We call such a change a probe.
All changes in this section are made from the same base pair and
are removed after the batch. We specify them by the vector $h$ in
$z+Rh$. The following is the problem at a single scale $s$.

\subsection{The terms each player needs}

Let $0<s\le1$, $H_s=I+sK$, and let $P=\diag(P_x,P_y)$ be invertible.
Each player knows only her own block of $P$. Write
\begin{equation}\label{eq:N}
 N_s=H_sP=
 \begin{pmatrix}P_x&U\\ V&P_y\end{pmatrix},
 \qquad U=sBP_y,\qquad V=-sB\tr P_x .
\end{equation}
For the moment suppose that
\begin{equation}\label{eq:invariant}
       \tfrac12\norm v\le\norm{N_s v}\le4\norm v
                   \quad\text{for all }v .
\end{equation}
We will preserve these bounds as $s$ increases to one.

The cross terms in $N_s\tr N_s$ cancel. In particular
\begin{align}
  N_s\tr N_s&=\diag(G_x,G_y),&
  G_x&=P_x\tr P_x+V\tr V,&
  G_y&=P_y\tr P_y+U\tr U,\label{eq:normal}\\
  N_s\tr g&=(b_x,b_y),&
  b_x&=P_x\tr g_x+V\tr g_y,&
  b_y&=P_y\tr g_y+U\tr g_x .\notag
\end{align}
At $s=1$, each player can thus compute her part of the solution
of \eqref{eq:Newton} as $h_i=-P_i G_i^{-1}b_i$, $i=x,y$.

Fix $\rho=1/16$. An offset $\rho s P_i v$ by one player,
$\norm v\le1$, changes the other player's mean measurement by
$\rho Uv$ or $\rho Vv$. By \eqref{eq:skew} and \eqref{eq:invariant},
\begin{equation}\label{eq:probe}
       \norm{\rho sPv}\le1/4,\qquad
       \norm{K\rho sPv}\le1/4
                   \quad\text{if }\norm v\le1 .
\end{equation}
Thus Lemma~\ref{lem:central}(ii) applies to every such probe.

First play the base pair for one batch. Then take turns making
the probes $\rho s P_x e_l$, $1\le l\le m-1$, and
$\rho s P_y e_j$, $1\le j\le n-1$. The row player estimates $U$
by subtracting her base measurement from each measurement during
the column probes and dividing by $\rho$. The column player
likewise estimates $V$. Each has just estimated the matrix needed
by the other in \eqref{eq:normal}.

\subsection{Sending the estimates through play}\label{sec:binary}

The column player wants to convey $V$ and $g_y$. A probe in
direction $u$ changes the row player's mean measurement by
$\rho Uu$. The column player does not know $U$. She can nevertheless
choose $u$ so that a small change certifies that both $V\tr V$
and $V\tr g_y$ can be omitted from \eqref{eq:normal} when $g_y$
is bounded.

\begin{lemma}\label{lem:direction}
Under \eqref{eq:invariant}, given $P_y$ and a matrix $\widehat V$
with $\norm{\widehat V-V}\le e$, the column player can choose a
unit vector $u$ such that
\begin{equation}\label{eq:gain}
                   \norm V\le16\norm{Uu}+2e .
\end{equation}
\end{lemma}

\begin{proof}
If the smallest singular value of $P_y$ is at most $1/4$, take
a corresponding right singular vector $u$ of norm one. Then
\[
        \norm{Uu}^2\ge 1/4-\norm{P_yu}^2\ge3/16 ,
\]
which suffices since $\norm V\le4$.
Otherwise $\norm{P_y^{-1}}\le4$. Take a unit vector $v$ maximizing
$\norm{\widehat V\tr v}$ and set
$u=P_y^{-1}v/\norm{P_y^{-1}v}$. By \eqref{eq:N},
\[
 \norm V-2e\le\norm{V\tr v}
      \le4\norm{sBv}
      =4\norm{Uu}\,\norm{P_y^{-1}v}
      \le16\norm{Uu}.
\]
\end{proof}

All choices in ties can be made by a fixed measurable convention.
For example one may normalize the projection of the first coordinate
vector with nonzero projection onto the relevant singular subspace.

Fix $\tau=10^{-6}$ and $\eta=\tau/256$.

\begin{lemma}\label{lem:binary}
Suppose $\norm g\le1/16$ and \eqref{eq:invariant} holds. With
$O(d^2\log(ed))$ additional batches the row player can either
\begin{enumerate}
\item[(i)] estimate $[\,V\ \ g_y\,]$ to operator norm error at most
$\tau$, or
\item[(ii)] conclude that $\norm V\le24\tau$.
\end{enumerate}
The column player obtains the analogous conclusion for
$[\,U\ \ g_x\,]$. The required measurement errors are at most
$\eta/\sqrt d$ in the base and coordinate batches and $\eta$ in
the additional batches.
\end{lemma}

\begin{proof}
Each column of $\widehat V$ has error at most
$2\eta/(\rho\sqrt d)$, so
$\|\widehat V-V\|_{\rm F}\le2\eta/\rho=\tau/8$.
Choose $u$ by Lemma~\ref{lem:direction}. In a first batch the column
player uses $\rho sP_yu$. The row player estimates $a=Uu$ by
subtracting her base measurement and dividing by $\rho$, with
error at most $\tau/8$. She need not know $u$.

The column player rounds the entries of
$[\,\widehat V\ \ \widehat g_y\,]$ to the nearest point of the
uniform grid with $D=\lceil40d/\tau\rceil$ equal intervals in
$[-5,5]$, clipping to that interval first. Each grid point takes
$\lceil\log_2(D+1)\rceil$ binary digits.
In each subsequent batch she uses $\rho sP_yu$ for a one and
$-\rho sP_yu$ for a zero, in a fixed order of entries and digits.
She does this regardless of what the row player inferred from
the first batch.
The row player stays at $x$ throughout.

If $\norm{\widehat a}<\tau$, the row player ignores the digits.
By \eqref{eq:gain},
$\norm V\le16(\tau+\tau/8)+2\tau/8<24\tau$, giving (ii).
Otherwise, in a batch with sign $\sigma$, the row player obtains
a vector $r$ within $\tau/8$ of $\sigma a$ by the same subtraction
and division as before. Since
$\norm{r-\sigma\widehat a}\le\tau/4<\norm{\widehat a}$,
the sign of $\widehat a\tr r$ is $\sigma$. Thus all digits are
read correctly. Each true entry lies in $[-5,5]$, so clipping
cannot increase the error. The rounding error per entry is at
most $5/D$. There are at most $d^2$ entries, giving a Frobenius
error at most $\tau/4$ in addition to the original $\tau/8+\eta$.
This proves (i).

Reverse roles, using the estimates already stored. The two
directions together require two initial batches and
$[m(n-1)+n(m-1)]\lceil\log_2(D+1)\rceil$ digit batches.
\end{proof}

A digit here specifies a distribution used for an entire batch.
The action drawn at any one date is private and is sampled afresh.
All observations used to infer a digit are the receiver's own
action--loss pairs. The sender needs no confirmation that the
receiver could distinguish the two signs.

\subsection{Increasing the scale}

A \emph{centering step} at parameter $\mu$ uses successive
scales $s$ at the same base pair. We call the measurements
accurate if each meets the tolerance of Lemma~\ref{lem:binary}.

\begin{proposition}\label{prop:step}
If $\norm{g_\mu(z)}\le1/16$ and the measurements are accurate,
the centering step returns a pair with residual at most $1/64$.
Every pair played during the step has gap at most $2d\mu$.
The number of scales is at most
$1+\lceil\log_+(1/\mu)/\log 2\rceil$, where $\log_+ v=\max(0,\log v)$.
\end{proposition}

\begin{proof}
Start at $s=\min(1,\mu)$ with $P=I$. By \eqref{eq:skew} and
$\norm K\le1/\mu$ the singular values of $N_s$ are in $[1,\sqrt2]$.
At each scale repeat the base and coordinate batches and exchange
estimates as in Lemma~\ref{lem:binary}.

The row player forms $\widehat G_x,\widehat b_x$ from \eqref{eq:normal}
using her own $P_x,\widehat g_x$ and the estimates in (i).
In case (ii) she sets the terms $V\tr V,V\tr g_y$ to zero.
The column player does the same for her block. The two players
need not be in the same case. For $i=x,y$,
\begin{equation}\label{eq:error}
       \norm{\widehat G_i-G_i}\le10^{-5},\qquad
       \norm{\widehat b_i-b_i}\le10^{-5}.
\end{equation}
Indeed, in case (i) the error in the quadratic term is at most
$(8+\tau)\tau$ and that in $b_i$ at most
$4\eta+(4+1/16+\tau)\tau$. In case (ii) the omitted terms have
norms at most $(24\tau)^2$ and $24\tau/16$, respectively.

For $s<1$ put
\begin{equation}\label{eq:scaling}
        P_i^+=P_i\widehat G_i^{-1/2},\qquad s^+=\min(1,2s).
\end{equation}
Write $G=N_s\tr N_s$ and $\widehat G=\diag(\widehat G_x,\widehat G_y)$.
Since $G\succeq I/4$, we have
\[
 (1-4\cdot10^{-5})G\preceq\widehat G
       \preceq(1+4\cdot10^{-5})G .
\]
Thus $(H_sP^+)\tr H_sP^+=\widehat G^{-1/2}G\widehat G^{-1/2}$
has all eigenvalues between $0.99^2$ and $1.01^2$.
By \eqref{eq:skew},
$\norm{H_s v}\le\norm{H_{s^+}v}\le2\norm{H_s v}$ for every $v$.
This proves \eqref{eq:invariant} at the next scale. It also explains
why the accuracy required of a measurement does not depend on the
number of scales. We estimate the normal equations anew for the
actual $P$ at each scale.

At $s=1$, take $a_i=-\widehat G_i^{-1}\widehat b_i$ and $h_i=P_i a_i$.
The ideal solution $a_*=-N_1^{-1}g$ satisfies $\norm{a_*}\le1/8$.
By \eqref{eq:error} and $\norm{\widehat G^{-1}}\le8$,
\[
 \norm{g+(I+K)h}\le4\norm{a-a_*}
   \le4\cdot8\big(\sqrt2+1/8\big)10^{-5}<1/256 .
\]
Make $z+Rh$ the new base pair. Lemma~\ref{lem:central}(i) proves
the centering assertion. All the preceding probes satisfied
\eqref{eq:probe}, so part (ii) of that lemma proves the gap assertion.
The scale count follows from doubling.
\end{proof}

\paragraph{Arbitrary histories.}
To define the rules on all histories, project the eigenvalues of
each $\widehat G_i$ onto $[1/8,32]$ before use, divide each new
$P_i$ by $\max(1,\norm{P_i}/4)$ and project each final $h_i$ onto
the ball of radius $1/4$. Interpret unused binary words as zero.
These conventions have no effect in the proof of
Proposition~\ref{prop:step}. They keep $P_i$ invertible and every
distribution interior even after an inaccurate measurement.
Each new centering step begins with $P=I$.

\paragraph{If only one player moves.}
Suppose the column player stays at $y$ during the entire step and
the row player runs her rule without being told this. Every row
measurement has the same target $g_x$. With accurate measurements
the row player's estimate of $Uu$ therefore has norm at most
$2\eta/\rho=\tau/8$. She ignores the digits at every scale and
omits both cross terms. Her equations are thus the
one-player equations with $K=0$. If $\norm{g_x}\le1/16$, the same
calculation gives a new row residual at most $1/64$, regardless of
the column residual. This assertion concerns the moving player
only. We use it when the two players disagree on whether a new
start is needed.

If the column player has only one action, the row player simply
uses one base batch per step and takes $h_x=-\widehat g_x$ with
the same projection. No probes or restart tests are needed for
the column player. The row player uses the first test below and
restarts on her own if necessary. The case of a single row is
symmetric. With one action each the gap is zero.

\section{Returning to the regularized game}\label{sec:recovery}

Set
\[
  \mu_0=128,\qquad \beta=1+\frac1{128\sqrt d},\qquad
  \mu_k=\mu_0\beta^{-k}\quad(k\ge0).
\]
At the uniform pair, $Q\tr\one=0$ and
$\norm{g_{\mu_0}}\le\sqrt2/128$. For a fixed pair,
\begin{equation}\label{eq:path}
 g_{\mu_{k+1}}=\beta g_{\mu_k}+(\beta-1)Q\tr\one,\qquad
 \norm{g_{\mu_k}}\le1/64
 \ \Longrightarrow\ \norm{g_{\mu_{k+1}}}<1/32-1/1024 .
\end{equation}
The same statements apply to a single player facing any fixed
opponent, starting from her own uniform distribution.

If all measurements were accurate, it would suffice to perform
one centering step at each successive $\mu_k$. A small probability
of failure at the first step, however, would give a fixed error
term in the second moment at every later date. We arrange that an
accurate phase ends at a suitable pair whatever its starting point.
The players must do this without a common decision to restart.

\subsection{The two tests and the restart}

Start phase zero at the uniform pair. Each subsequent phase starts
at the pair left by the preceding one. Call this starting pair the
incumbent. Both players reserve the same dates for each of the
following operations. All batch lengths are specified in
Section~\ref{sec:time}.

\paragraph{First test.}
Play the incumbent for one batch at scale $\mu_k$. A player decides
to restart if the norm of her measured block of $g_{\mu_k}$ exceeds
$1/32$.

\paragraph{Second test.}
Reserve $m$ batches for the row player and then $n$ for the column
player. On her own list, a player who decided to restart in the
first test plays $(v+e_j)/2$ for each of her actions $j$ in order,
where $v$ is her incumbent. A player who did not so decide keeps
her incumbent. On the other player's list each player always keeps
her incumbent.

At the end of both lists a player who has yet to decide to restart
compares each of her measurements on the other player's list with
her measurement in the first test, all at the incumbent in her
own coordinates and at scale $\mu_k$. She also decides to restart
if the norm of any difference exceeds $1/256$.

\paragraph{Restart.}
Reserve a centering step at each of $\mu_0,\ldots,\mu_k$ in order.
A player restarting uses her uniform distribution as the initial
base, and performs these steps. A player continuing plays her
incumbent throughout this time and makes no updates.

\paragraph{Common step.}
Starting from the distributions just obtained, both players
perform one centering step at $\mu_k$. Its output is the incumbent
for the next phase.

\begin{lemma}\label{lem:recover}
Suppose all measurements used in phase $k$ are accurate, with error
at most $1/4096$ in the two tests. The final pair satisfies
$\norm{g_{\mu_k}}\le1/64$ for every interior starting pair.
If the preceding phase was also accurate, or if $k=0$, the gap at
every date of phase $k$ is at most $2d\mu_k$.
\end{lemma}

\begin{proof}
If both players restart, \eqref{eq:path} and
Proposition~\ref{prop:step} give a joint residual of norm at most
$1/64$ just before the common step. If neither restarts, the first
test bounds each block by $1/32+1/4096$.

Suppose just one player restarts. She must have decided to do so
in the first test, since with two unchanged distributions all
differences in the second test would have norm at most $2/4096$.
By the one-player calculation and \eqref{eq:path}, she finishes
her restart with her own residual of norm at most $1/64$.

Consider the player continuing. Write $f(w)$ for her block of the
true residual at the incumbent when the other player uses $w$.
She has tested every midpoint between the other player's incumbent
$v$ and a pure action. Since $f$ is affine in $w$,
\[
 \norm{f(e_j)-f(v)}
   =2\norm{f((v+e_j)/2)-f(v)}
   \le 2(1/256+2/4096).
\]
The bound extends to every mixture. Thus throughout the restart
her residual has norm at most
$1/32+1/128+5/4096<1/24$.

In each case the joint residual before the common step has norm
at most $\sqrt2/24<1/16$. Proposition~\ref{prop:step} therefore
gives the first assertion. If the preceding phase was accurate,
\eqref{eq:path} ensures that neither player decides to restart
in the first test. The uniform pair gives the same conclusion
at phase zero. The second test then changes no decision. Until
the common step all dates use the incumbent, and the gap bound
follows from Lemma~\ref{lem:central} and Proposition~\ref{prop:step}.
\end{proof}

\section{Number of observations}\label{sec:time}

All logarithms are natural unless a base is specified.
Let $\F_k$ be the event that the measurements used in phase $k$
are accurate. A measurement of tolerance $\eps$ at scale $\mu_j$
in that phase uses
\begin{equation}\label{eq:length}
 \begin{split}
 \Lambda_k&=\log\frac{C_0 d^4(k+1)^4}{\delta\min(1,\mu_k^2)},\\
 N_{k,j}(\eps)&=\left\lceil
           128(1+\mu_j^{-2})\eps^{-2}\Lambda_k\right\rceil
 \end{split}
\end{equation}
dates, for an absolute $C_0$ chosen below. For both tests take
$j=k$ and $\eps=1/4096$. In a centering step the tolerances are
those of Lemma~\ref{lem:binary}. A player who keeps her incumbent
during a restart reserves exactly the same number of dates as if
she had restarted.

\begin{lemma}\label{lem:sample}
Conditional on any joint past at the start of phase $k$,
\[
           \Prob(\F_k^c\mid\text{past})
           \le\frac{\delta\min(1,\mu_k^2)}{4(k+1)^2}.
\]
\end{lemma}

\begin{proof}
Condition on the joint past at the start of a batch. We give a
dimension-free estimate since the short batches of
Lemma~\ref{lem:binary} need only constant precision.
Let $W_a$ be $L^x_a e_{I_a}$ minus its conditional mean at date
$a$ in the batch, and put $S_l=\sum_{a=1}^l W_a$. The $W_a$ are
martingale differences of norm at most two.
For $r^2>4N$, stop at the first $l\le N$ with $\norm{S_l}\ge r$,
or at $N$ if there is none. Up to this stopping time the real
martingale with increments $2S_{a-1}\tr W_a$ has increments bounded
in absolute value by $4r$. If the level is reached, the stopped
martingale is at least $r^2-4N$, since
\[
           \norm{S_l}^2
             =\sum_{a\le l}\norm{W_a}^2+
                    2\sum_{a\le l} S_{a-1}\tr W_a .
\]
The Azuma--Hoeffding inequality gives
\[
 \Prob\big(\max_{l\le N}\norm{S_l}\ge r\mid\text{batch past}\big)
       \le\exp\left(-\frac{(r^2-4N)^2}{32Nr^2}\right).
\]
Taking $r=N\mu_j\eps$ and $N$ as in \eqref{eq:length} bounds the
probability of error greater than $\eps$ in \eqref{eq:batch} by
$e^{-\Lambda_k}$. The same proof applies to the column player.
The estimate uses the actual distributions in the batch, even if
earlier measurements were inaccurate.

Each scale uses $d-1$ base and coordinate batches and
$O(d^2\log(ed))$ additional batches. A step at $\mu_j$ uses
at most $1+j$ scales. Including both tests and all steps gives
at most $C d^3(k+1)^2$ measurements in phase $k$. Fix $C_0$ in
\eqref{eq:length} at least four times this absolute constant and
at least $e$. A conditional union bound proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The preceding construction specifies local rules. In particular
the time of every measurement, probe and response is fixed before
play. Each choice of a direction, sign, decoded value or restart
uses only the deciding player's own data. No decision by one
player changes the dates reserved by the other.

By Lemma~\ref{lem:sample}, with probability at least $1-\delta$
all phases are accurate. On this event Lemma~\ref{lem:recover}
gives $\gap(z_t)\le2d\mu_k$ at every date of phase $k$.
For a fixed $t$ in that phase, with $\F_{-1}$ the sure event,
the same lemma and $\gap\le1$ give
\begin{equation}\label{eq:rms}
  \E\gap(z_t)^2\le4d^2\mu_k^2+\Prob(\F_{k-1}^c)+\Prob(\F_k^c)
                  \le C d^2\mu_k^2 .
\end{equation}
Here $k$ is deterministic. A guarantee on the event that no error
ever occurs would by itself leave a term of order $\delta$ in
\eqref{eq:rms}.

Put $A_d=d^2\log(ed)$. Each scale uses $O(d)$ batches with
inverse squared tolerance $O(d)$ and $O(A_d)$ with constant
tolerance. By \eqref{eq:length} the number of dates at each
scale in a step at $\mu_j$ during phase $k$ is at most
\begin{equation}\label{eq:scale-cost}
                  C A_d(1+\mu_j^{-2})\Lambda_k .
\end{equation}

Let $T_k$ be the last date of phase $k$. Counting all reserved
dates, including those on which the players keep the incumbent,
we obtain
\begin{align*}
 T_k
 &\le C A_d\Lambda_k(1+\log_+(1/\mu_k))
            \sum_{\ell=0}^k\sum_{j=0}^\ell (1+\mu_j^{-2})\\
 &\le C d A_d\Lambda_k(1+\log_+(1/\mu_k))\mu_k^{-2}.
\end{align*}
Indeed $1+\mu_j^{-2}\le(1+\mu_0^2)\mu_j^{-2}$ and
$\sum_{r\ge0}(r+1)\beta^{-2r}=(1-\beta^{-2})^{-2}=O(d)$.
For $t$ in phase $k\ge1$, the previous phase contains a batch of
length at least $\mu_{k-1}^{-2}$. Hence $\mu_k^{-1}\le\beta\sqrt t$.
Also $k+1\le t$. It follows that
$\Lambda_k=O(\log(edt/\delta))$ and
$1+\log_+(1/\mu_k)=O(\log(et))$, including $k=0$.
Using $t\le T_k$, we conclude that
\[
       d\mu_k\le C d^{3/2}\sqrt{A_d}
              \sqrt{\frac{\log(et)\log(edt/\delta)}{t}} .
\]
Substituting $A_d=d^2\log(ed)$ gives \eqref{eq:bound} and
the root-mean-square assertion.
\end{proof}

\paragraph{Acknowledgment.}
The author used OpenAI's Codex to help develop and check the
arguments for the Newton step and the information bound, and
to draft and revise the manuscript.

\clearpage
\appendix
\section{Directional responses}\label{sec:directions}

As in Section~\ref{sec:two}, a player can vary her distribution
in proportion to a loss estimate. This gives another way to
obtain the two alternatives of Lemma~\ref{lem:binary}. Assume
\eqref{eq:invariant} and $\norm g\le1/16$. We keep the base and
coordinate batches of Section~\ref{sec:solve}. The column player
measures $w_0=g_y$ and $w_l=g_y+\rho V e_l$ for $1\le l<m$.
All these targets have norm at most $1/16+4\rho<1$. She projects
each measurement onto the unit ball, obtaining $\widehat w_l$.
For each $0\le l<m$ and each $u$ in
\[
 \U_b=\{e_j:1\le j\le b\}
 \ \cup\ \{(e_i\pm e_j)/\sqrt2:1\le i<j\le b\},
 \qquad b=n-1,
\]
she plays the displacement $h_y=-\rho sP_y u\,u\tr\widehat w_l$.
The row player stays at $x$, subtracts her base measurement and
divides by $-\rho$. Write $\widehat r_{u,l}$ for the result.
With exact measurements she would obtain
\[
 r_{u,l}=Uu\,u\tr w_l,\qquad
 u\tr w_l=\frac{(Uu)\tr r_{u,l}}{\norm{Uu}^2}\quad(Uu\ne0).
\]
Even a rank-one $U$ suffices to recover the entire vector. Choose
$i$ with $Ue_i\ne0$. For every $j\ne i$ at least one of
$U(e_i+e_j)$ and $U(e_i-e_j)$ has norm at least $\norm{Ue_i}$.
The corresponding projection and the $i$th coordinate determine
the $j$th coordinate. Both signs are tried in a fixed order.
The players then reverse roles using their stored measurements.

\paragraph{Accuracy.}
Suppose each measurement has error at most
$\eps=\tau^2/(10^4d^{3/2})$. Each column of $\widehat U$ has
error at most $2\eps/\rho$. Choose $i$ maximizing
$\norm{\widehat Ue_i}$. If this maximum is less than $\tau/\sqrt b$,
then $\norm U\le\|\widehat U\|_{\rm F}+2\sqrt b\,\eps/\rho\le2\tau$.
Since $P_y\tr P_y+U\tr U\succeq I/4$, we have
$\norm{P_y^{-1}}\le3$, whence $\norm{sB}\le6\tau$ and
$\norm V\le24\tau$. This gives (ii).

Otherwise use $e_i$ and for each $j\ne i$ the sign giving the larger
$\norm{\widehat U(e_i\pm e_j)}$. For each selected unit vector
$u$, $\norm{\widehat Uu}\ge\tau/\sqrt{2b}$. Projection does not
increase the column player's error. Using $\norm U\le4$ and the
fact that $u$ has at most two nonzero coordinates, we obtain
\[
 \norm{\widehat r_{u,l}-r_{u,l}}\le(2/\rho+4)\eps,\qquad
 \norm{(\widehat U-U)u}\le 2\sqrt2\,\eps/\rho .
\]
Writing $\alpha=u\tr w_l$, we have $|\alpha|\le1$. The row player
uses $\widehat\alpha=(\widehat Uu)\tr\widehat r_{u,l}/\norm{\widehat Uu}^2$.
The two bounds give
\[
 |\widehat\alpha-\alpha|
 \le\frac{\norm{\widehat r_{u,l}-r_{u,l}}+
             |\alpha|\norm{(\widehat U-U)u}}{\norm{\widehat Uu}}
 \le 120\sqrt d\,\eps/\tau .
\]
Subtraction recovers each coordinate of $w_l$ to error at most
$300\sqrt d\,\eps/\tau$. Since $Ve_l=(w_l-w_0)/\rho$, the
Frobenius error in $[\,V\ \ g_y\,]$ is at most
$10^4d^{3/2}\eps/\tau=\tau$, giving (i).

\paragraph{Convergence.}
Projection ensures \eqref{eq:probe}, and $\eps\le\eta$, so
Proposition~\ref{prop:step} applies. Against a fixed opponent each
column of $\widehat U$ has norm at most $2\eps/\rho<\tau/\sqrt b$.
Thus a player restarting alone omits both cross terms as required
in Lemma~\ref{lem:recover}. Each scale uses $d-1$ initial batches
and $m(n-1)^2+n(m-1)^2$ responses since $|\U_b|=b^2$.
Lemma~\ref{lem:sample} still applies with $C_0$ chosen for this
count. With $O(d^3)$ batches of inverse squared tolerance $O(d^3)$,
\eqref{eq:scale-cost} holds with $A_d=d^6$. Section~\ref{sec:time}
then gives both bounds of Theorem~\ref{thm:main} with $d^{9/2}$
in place of $d^{5/2}\sqrt{\log(ed)}$.
\end{document}